\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,margin=1.08in,top=1in,bottom=1.04in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Explicit Polylogarithmic-Seed Pseudorandom Generators for Joint Laws of Unrestricted Polynomial Thresholds and for Real Polynomial Phases on the Boolean Cube},
pdfauthor={Qian Peng and Peiwei Wu},
pdfsubject={Pseudorandomness for polynomial tests on the Boolean cube}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ph}{\mathcal P}
\newcommand{\pv}{\mathbf P}
\newcommand{\cube}[1]{\{-1,1\}^{#1}}
\newcommand{\tv}{d_{\rm TV}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\DeclareMathOperator{\tr}{tr}
\title{\vspace{-2.4em}\Large\bfseries
Explicit Polylogarithmic-Seed Pseudorandom Generators\\
for Joint Laws of Unrestricted Polynomial Thresholds\\
and for Real Polynomial Phases on the Boolean Cube}
\author{Qian Peng\thanks{Corresponding author: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{December 27, 2026}

\begin{document}
\maketitle
\vspace{-1.4em}
\begin{abstract}
We construct an explicit generator on the Boolean cube that preserves the
joint law of any \(k\) real polynomial thresholds of degree at most \(d\)
to total variation error \(\varepsilon\). For every fixed \(d\ge1\) it uses
\[
 O_d\!\left(\log(n+1)+k\log^{d+1}(2k/\varepsilon)\right)
\]
uniform bits and runs in polynomial time in \(n+k+\log(1/\varepsilon)\).
The polynomials may share variables, have arbitrary coefficients and
vanish on large sets. A single signed hash reduces the dimension for
the entire vector of labels. We control adaptive restrictions by
counting how often each polynomial causes a query and by undoing the
effect of the queried buckets before comparing smooth tests.
On the smaller cube we expand each joint event into polynomial phases.
For \(e^{iP}\) we obtain error \(\varepsilon\) in expectation using
\(O_d(\log^d(n+1)\log(2n/\varepsilon))\) bits. The proof transfers a
fourth moment bound for a spectral residual from uniform inputs to
two independently masked inputs.
\end{abstract}

\section{Introduction}\label{sec:intro}
Suppose two tests read the same input and report the signs of two
polynomials. Even exact sampling of both marginal laws leaves their
agreement probability undetermined. For example, two independent
uniform signs and two copies of one uniform sign have identical
marginals, yet their agreement probabilities differ by \(1/2\).
We seek a single distribution on inputs that preserves the probability
of \emph{every} event in the answers to \(k\) such tests.

Write \(U_n\) for a uniform point of \(\cube n\) and
\(h(v)=\lceil\log_2(v+1)\rceil\) for integers \(v\ge0\).
For a tuple \(\pv=(P_1,\ldots,P_k)\) of real polynomials let
\[
 S_{\pv}(x)=(\ind_{\{P_j(x)\ge0\}})_{j=1}^k .
\]
We write \(\tv\) for the maximum absolute difference of event
probabilities. Throughout, each generator name denotes either the map
or its output on a uniform binary seed, as indicated by the argument.

\begin{theorem}[Joint thresholds]\label{th:joint}
Fix an integer \(d\ge1\). For all integers \(n,k,a\ge1\) there is an explicit map
\(G_{d,n,k,a}\colon\{0,1\}^r\to\cube n\) with \(r\le n\) and
\[
 r=O_d\!\left(\log(n+1)+k(a+h(k)+1)^{d+1}\right).
\]
For every tuple \(\pv\) of \(k\) polynomials of degree at most \(d\),
\begin{equation}\label{eq:joint}
 \max_{F\subseteq\{0,1\}^k}
 \big|\Pr[S_{\pv}(G_{d,n,k,a})\in F]-\Pr[S_{\pv}(U_n)\in F]\big|
 \le 2^{-a}.
\end{equation}
The map is computable in time polynomial in \(n+k+a\) from these
integer parameters and the seed alone.
\end{theorem}

Thus \(a=\lceil\log_2(1/\varepsilon)\rceil\) suffices for
\(0<\varepsilon<1\). The maximum in \eqref{eq:joint} includes every
Boolean function of the labels, in particular their intersection.
The same law handles strict thresholds by complementing the test for
\(-P_j\). To record zero separately, use the construction for \(2k\)
gates and read both \(P_j\) and \(-P_j\).
For tests of the answers with values in \([-1,1]\), increasing \(a\)
by one suffices, since the sum of the absolute differences of the point
masses equals twice the total variation distance. Passing between bits
and signs by an affine substitution preserves the degree bound.

\begin{theorem}[Real polynomial phases]\label{th:phase}
For fixed \(d\ge1\) and integers \(m,p\ge1\), put
\(H=\lceil\log_2 m\rceil\). There is an explicit generator \(D\)
on \(\cube m\) with
\[
 \sup_{\deg P\le d}
 \left|\E e^{iP(D)}-\E e^{iP(U_m)}\right|\le 2^{-p}.
\]
Its seed length is \(O_d((p+H+1)(H+1)^d)\), capped at \(m\).
Evaluation takes polynomial time in \(m+p\). The supremum is over
all real coefficients.
\end{theorem}

For example, the phase theorem controls every Fourier coefficient of
the joint distribution of several real polynomials modulo \(2\pi\),
since any integer linear combination still has degree at most \(d\).
This is a bound on each character separately. The total variation
statement in Theorem~\ref{th:joint} concerns the finite vector of
threshold labels.

\subsection{Previous work and the dimension cost}
For a single threshold on the cube, Meka and Zuckerman~\cite{MZ}
constructed generators for low-degree polynomials and obtained
\(O(\log(n+1)+a^2)\) bits for halfspaces. For degree \(d\),
Kabanets and Lu~\cite{KL} obtained
\(\exp(O(\sqrt{d\log(n+1)}))\log^2(1/\varepsilon)\) bits.
Kane and Rao~\cite{KR} used dimension reduction to obtain
\(O(\log(n+1)+(1/\varepsilon)^{o(1)})\) bits for a quadratic threshold.
Our quadratic construction~\cite{PW} gave
\(O(\log(n+1)+a^{10})\) bits for that case.
For \(k=1\), Theorem~\ref{th:joint} gives
\(O_d(\log(n+1)+a^{d+1})\), including the exponent three for quadratics.

For several gates, Gopalan, O'Donnell, Wu and Zuckerman~\cite{GOWZ}
studied functions of halfspaces under product distributions, including
the uniform cube. Yao and Zhao~\cite{YZ} gave a generator
for arbitrary functions of \(k\) degree-\(d\) thresholds under the
standard \emph{Gaussian} law, with seed length
\(\operatorname{poly}(k,d,1/\varepsilon)\log n\) for \(n\ge2\).
The distinction between the two input laws matters at ties. The
polynomial \(x_1-x_2\) vanishes on half of the sign cube and almost
surely avoids zero under independent normals.
On the cube, Asagiri and Chen~\cite{AC} give a sharp-order bound
\(\Theta_d(k^2/\varepsilon^2)\) on the independence level sufficient
in the worst case for joint thresholds. Our task is to construct one
particular law, so we can use properties beyond its independence level.

For phases, Gopalan, Kane and Meka~\cite{GKM} obtained nearly
logarithmic seed length for Fourier transforms of linear functions.
Treating monomials as independent coordinates would lose identities such
as \((x_1x_2)(x_2x_3)=x_1x_3\). Lee, Lovett, Nareddy and
Viola~\cite{LLNV} give \(2^{O(dq^2)}\log(n/\varepsilon)\) bits for
polynomials modulo \(q\) on bits. The exact threshold representation
in Section~\ref{sec:fourier} uses a modulus that can grow factorially
in the number of monomials. We need the same phase estimate at every
frequency, regardless of this modulus.

\subsection{How the two generators fit together}
For a direct expansion of a joint event on \(n\) signs, it suffices to use
\(p=O_d(a+k\log(n+1))\) bits of phase precision. With
Theorem~\ref{th:phase} this already gives a seed of length
\[
 O_d\!\left((a+k\log(n+1))\log^d(n+1)\right).
\]
To separate the cost of dimension from that of accuracy, we first
map \(m\) signs to \(n\) signs by a random signed hash common to all
\(k\) gates. It costs \(O_d(\log(n+1))\) bits and allows
\(\log(m+1)=O_d(a+h(k)+1)\). The improvement comes from proving
that this single reduction preserves the \emph{joint} law. Separate
reductions of individual gates would leave their correlations uncontrolled.

There are two uses of independence in this argument. In the phase
generator, terms meeting both halves of a split drop in degree upon
fixing either half. This allows us to reuse a seed across the split in
the spirit of Impagliazzo, Nisan and Wigderson~\cite{INW}. We supply
two fresh lower-degree masks. A singular value decomposition under
uniform input isolates products of one-block functions. We bound the
remaining correlation under the actual masked input by changing the
four variables of a fourth moment one at a time
(Sections~\ref{sec:seed}--\ref{sec:phase}).

In the dimension reduction, a query made for one gate can make another
gate irregular. One decision tree therefore monitors all gates.
Even on a finished path, conditioning on the queried bucket labels
would alter the distribution of the remaining labels. We instead
overwrite the queried buckets, estimate the change and restore the
original law before applying a Gaussian comparison
(Sections~\ref{sec:reduce}--\ref{sec:paths}). Section~\ref{sec:map}
specifies the full evaluator. It uses only integer arithmetic.

\section{Random bits for the construction}\label{sec:seed}
Let \(w(v)\) be the least power of two at least \(\max(1,v)\).
We specify a binary field of dimension \(r\) for each \(r\) that is a
power of two. The first coordinate is the low bit of an integer
label, and \(\pi\) projects to that coordinate.

\paragraph{Field arithmetic.}
Start with \(\mathbb F_2\) and \(c=1\). Given the field of dimension
\(r\) and an element \(c\) of absolute trace one, adjoin a root \(z\)
of \(z^2+z+c\). Record \(v+v'z\) in the two successive blocks \(v,v'\)
and replace \(c\) by \(cz\). To verify the construction, in the old
field \(x^{2^r}=x\), as is seen for \(x\ne0\) by multiplying all
nonzero elements by \(x\) and comparing products. Hence
\(\tr(x)=\sum_{j=0}^{r-1} x^{2^j}\) satisfies
\(\tr(x)^2=\tr(x)\) and \(\tr(x^2+x)=0\).
The quadratic has no old root, so the quotient by it is a field by
the Euclidean algorithm. The old elements exhaust the roots of
\(X^{2^r}-X\), and thus \(z^{2^r}=z+1\), the other root of the
quadratic. Pairing the two halves of the trace of \(cz\) now gives
the old trace of \(c\). This proves the invariant. Multiplication
takes a constant number of half-size multiplications and linear
additional work, hence polynomial time in \(r\).

\paragraph{Limited independence.}
For \(v\le 2^r\), evaluate a polynomial with \(s\) independent
uniform field coefficients, in order of increasing degree starting at
zero, at labels \(0,\ldots,v-1\). At \(t\le s\) distinct points
\(x_1,\ldots,x_t\) the evaluation map is onto by interpolation with
\(\prod_{j\ne i}(X-x_j)/(x_i-x_j)\). Its fibers have equal size by
linearity. The evaluations are therefore \(s\)-wise uniform, as are
their projections onto any fixed initial block of bits.

\paragraph{A shift of small bias.}
For \(1\le v\le 2^j\) and \(t\ge1\), use \(2w(t+j)\) random bits
for independent field elements \(\alpha,\beta\) in dimension \(w(t+j)\).
Define \(Z(v,j,t)\) by its \(v\) bits
\(\pi(\beta\alpha^\ell)\), \(0\le\ell<v\), starting with
\(\alpha^0=1\) also at zero. For any nonempty set \(S\) of positions,
the corresponding parity is fair conditional on \(\alpha\) unless
\(\sum_{\ell\in S}\alpha^\ell=0\). Indeed, multiplication by a nonzero
element permutes the field. Successive division by linear factors
bounds this exception by \((v-1)2^{-w(t+j)}\le2^{-t}\).

For a uniform \(v\)-bit seed \(V\) independent of \(Z=Z(v,j,t)\),
the seed \(V\oplus Z\) is also uniform. For any complex functions
\(f,g\) on the seed space, with norms under uniform measure,
\begin{equation}\label{eq:mix}
 \left|\E f(V)g(V\oplus Z)-\E f(V)\,\E g(V)\right|
 \le 2^{-t}\|f\|_2\|g\|_2 .
\end{equation}
The parity signs form an orthonormal basis, since distinct parities
are orthogonal and there are \(2^v\) of them. Expand both functions
in this basis. Averaging over \(V\) eliminates unequal indices, the
constant cancels, and Cauchy--Schwarz with the parity bound proves
\eqref{eq:mix}.

\section{Transferring a spectral bound to two masked inputs}\label{sec:spectral}
For a sign cube \(X\), let \(\ph_s(X)\) consist of the functions
\(e^{iP}\) for real \(P\) of degree at most \(s\). A law \(\mu\)
\emph{fools} \(\ph_s(X)\) to \(\eta\) if the expectation of each
member differs from its uniform expectation in modulus by at most
\(\eta\). Say that a representation \(\sum_j a_j F_j\), with
\(F_j\in\ph_s(X)\), has \emph{mass} at most \(L\) if
\(\sum_j|a_j|\le L\). Its error is at most \(L\eta\), and its sup
norm is at most \(L\). Mass bounds multiply under products and are
preserved by conjugation, since the phase class is closed under both
operations.

Consider a crossing monomial \(x_1x_2y_1\) in a cubic exponent.
Even though two of its coordinates lie on the left, every column
of its phase is a quadratic phase there, and every row is a linear
phase on the right. The same degree drop holds for a sum of arbitrary
crossing monomials. Our difficulty is that this information about
individual sections gives no useful bound on the rank of the matrix.
We approximate just its large singular modes. The error estimate
must hold under each conditional input law, even when that law is
supported on very few points.

\begin{lemma}[Truncation under product laws]\label{lem:residual}
Let \(X,Y\) be sign cubes. Suppose \(|A(x,y)|=1\) and each section
obtained by fixing one block is in \(\ph_s\) on the other.
For \(0<\gamma<1\) there is a decomposition
\begin{equation}\label{eq:separate}
 A=H+R,\qquad H(x,y)=\sum_\ell c_\ell u_\ell(x)\overline{v_\ell(y)},
 \qquad \sum_\ell c_\ell\|u_\ell\|_\infty\|v_\ell\|_\infty\le\gamma^{-3},
\end{equation}
with \(c_\ell>0\), independent of the following choices of laws.
If \(\mu,\nu\) each fool \(\ph_s\) on their respective blocks to
\(\eta\), then for \(|f|,|g|\le1\),
\begin{equation}\label{eq:residual}
 \left|\E_{\mu\times\nu} f(x)g(y)R(x,y)\right|
 \le \big(\gamma^2+4\eta(1+\gamma^{-3})^4\big)^{1/4}.
\end{equation}
\end{lemma}

\begin{proof}
Use uniform probability measures \(U_X,U_Y\) in the complex
\(L^2\) spaces. The operator and its adjoint are
\[
 Tv(x)=\E_{U_Y} A(x,y)v(y),\qquad
 T^*u(y)=\E_{U_X}\overline{A(x,y)}u(x).
\]
Take orthonormal eigenvectors \(v_\ell\) of \(T^*T\) for its positive
eigenvalues \(c_\ell^2\) and put \(u_\ell=Tv_\ell/c_\ell\).
For completeness, maximizing the quadratic form of \(T^*T\) on the
unit sphere gives an eigenvector by varying along perpendicular
vectors and their imaginary multiples. Iteration on the invariant
orthogonal complement gives an eigenbasis. The zero space is killed
by \(T\). Thus the \(u_\ell\) are orthonormal,
\(T^*u_\ell=c_\ell v_\ell\), and summing the displayed kernel for
\(H\) over \emph{all} positive modes gives \(A\). Orthogonality on
the product space yields \(\sum_\ell c_\ell^2=\E|A|^2=1\).

Retain in \(H\) the at most \(\gamma^{-2}\) modes with
\(c_\ell>\gamma\). The coefficients representing \(u_\ell\) by
columns of \(A\) are \(v_\ell(y)/(c_\ell|Y|)\), of absolute sum
\(\|v_\ell\|_1/c_\ell\le1/c_\ell\). The adjoint gives the same
bound for \(v_\ell\) using conjugate rows. These bounds also control
the sup norms. Each retained mode therefore contributes at most
\(1/c_\ell\) to the sum in \eqref{eq:separate} and to the mass of
either section. This proves \eqref{eq:separate} and gives each
section of \(R\) mass at most \(L_R=1+\gamma^{-3}\).

For independent \(x,x'\sim\mu\) and \(y,y'\sim\nu\) set
\[
 \begin{aligned}
 B_{\mu,\nu}(R)
 &=\E R(x,y)\overline{R(x',y)}R(x',y')\overline{R(x,y')}\\
 &=\E_{x,x'}\left|\E_y R(x,y)\overline{R(x',y)}\right|^2 .
 \end{aligned}
\]
Cauchy--Schwarz bounds the square of the left side of
\eqref{eq:residual} by \(\E_y|\E_x f(x)R(x,y)|^2\).
Expand this square and apply Cauchy--Schwarz to the pair \(x,x'\)
to bound the fourth power by \(B_{\mu,\nu}(R)\).
Under uniform input, orthogonality of the discarded modes gives
\[
 B_{U_X,U_Y}(R)=\sum_{0<c_\ell\le\gamma} c_\ell^4\le\gamma^2.
\]
Change the laws of the four independent vectors one at a time.
With three vectors fixed, exactly two factors are sections or
conjugate sections, with product of mass at most \(L_R^2\).
The other two factors are constants of product modulus at most
\(L_R^2\). Each change therefore costs at most \(\eta L_R^4\),
even at an intermediate step when the two copies have different
laws. This proves \eqref{eq:residual}.
\end{proof}

\begin{corollary}[Replacing correlated seeds]\label{cor:mix}
Let \(V,W\) have uniform marginals and satisfy \eqref{eq:mix} with
\(W\) in place of \(V\oplus Z\) and coefficient \(\lambda\).
Given \(V=v,W=w\), sample the two blocks independently from
\(\mu_v,\nu_w\), each fooling \(\ph_s\) to \(\eta\).
For \(A,f,g\) as in Lemma~\ref{lem:residual}, replacing the seeds
by independent uniform seeds changes the expectation of \(fgA\)
by at most
\begin{equation}\label{eq:decouple}
 \lambda\gamma^{-3}
 +2\big(\gamma^2+4\eta(1+\gamma^{-3})^4\big)^{1/4}.
\end{equation}
\end{corollary}
\begin{proof}
For each retained mode apply the mixing bound to
\(v\mapsto\E_{\mu_v} fu_\ell\) and
\(w\mapsto\E_{\nu_w} g\overline{v_\ell}\).
Their \(L^2\) norms are bounded by the two sup norms in
\eqref{eq:separate}. Bound the residual by \eqref{eq:residual}
at every fixed seed pair under each of the two seed laws.
\end{proof}

For integer \(b\ge1\), take \(\gamma=2^{-2b}\) and
\(\lambda,\eta\le2^{-40b}\). Then
\(4\eta(1+\gamma^{-3})^4\le2^{6-16b}\le2^{-4b}\), so
\eqref{eq:decouple} is at most \(5\cdot2^{-b}\).
The independence of the two fresh draws conditional on both seeds
will be important. Section~\ref{sec:shared} gives an example in
which even uniform conditional marginals alone give error one.

\section{Recursive generation of polynomial phases}\label{sec:phase}
Fix \(d,m,p\) as in Theorem~\ref{th:phase} and \(H=\lceil\log_2 m\rceil\).
The precision parameters are fixed throughout the recursion,
\[
 b_e=64^{d-e}(p+H+4),\qquad 1\le e\le d .
\]
Write \(D_{e,j}\) for a generator of \(2^j\) signs using \(r_{e,j}\)
bits, for \(0\le e\le d\) and \(0\le j\le H\). One bit \(b\) represents
the sign \((-1)^b\). At degree zero output all \(+1\) using no bits.
At \(j=0\) and \(e\ge1\) output one uniform sign using one bit.

For \(e,j\ge1\) put \(v=r_{e,j-1}\) and set
\begin{equation}\label{eq:rec}
 r_{e,j}=\min\{2^j,\ v+2w(40b_e+j)+2r_{e-1,j-1}\}.
\end{equation}
If \(r_{e,j}=2^j\), return uniform signs directly. Otherwise use
successive disjoint blocks of the seed for \(V\) of length \(v\),
the shift \(Z=Z(v,j,40b_e)\), and two independent copies \(M_1,M_2\)
of \(D_{e-1,j-1}\). The shift is well-defined since \(1\le v\le2^{j-1}\).
Concatenate
\[
 D_{e,j-1}(V)\odot M_1
 \qquad\text{and}\qquad
 D_{e,j-1}(V\oplus Z)\odot M_2 ,
\]
where \(\odot\) is coordinatewise multiplication. Take the first
\(m\) signs at the root. For the standalone generator, if
\(r_{d,H}\ge m\), simply use \(m\) uniform bits.

\begin{proof}[Proof of Theorem~\ref{th:phase}]
We show by induction on \(j\) that for every \(e\ge1\) the error on
\(\ph_e\) for the entire block \(D_{e,j}\) is at most
\begin{equation}\label{eq:recerr}
 5(2^j-1)2^{-b_e}.
\end{equation}
The degree-zero error for constant phases is zero, as are the errors
at uniform nodes. Consider a remaining node. Split the exponent into
the terms on the left, those on the right and the crossing terms,
assigning the constant to the left. The phase becomes
\(f(x)g(y)A(x,y)\). The degree of each crossing monomial in either
half is at most \(e-1\), so \(A\) satisfies the section hypothesis
of Lemma~\ref{lem:residual} with \(s=e-1\).

Conditional on both child seeds, the two blocks are independent
masks multiplied by fixed signs. Such multiplication preserves the
degree of every phase. For \(e\ge2\) the inductive mask error is at
most \(5\cdot 2^{H-64b_e}\le2^{-40b_e}\), and for \(e=1\) the
required error is zero. By \eqref{eq:mix} and
Corollary~\ref{cor:mix}, we can now replace the two child seeds
by independent seeds at cost at most \(5\cdot2^{-b_e}\).

After this change, the two blocks are independent. For each in turn,
fix the opposite block and the mask of the current block. The remaining
test of the same-degree child is a phase of degree at most \(e\).
Replacing that child by uniform signs leaves the masked output uniform.
The two replacements cost at most twice \eqref{eq:recerr} at \(j-1\),
which proves the induction. At the root \(5\cdot2^{H-b_d}\le2^{-p}\).
Ignoring padded coordinates preserves the degree bound.

The shared seed enters \eqref{eq:rec} once, although its two uses
both contributed to the error. Since \(j\le b_e\), we have
\(2w(40b_e+j)\le164b_e\). Put \(b_*=64^{d-1}(p+H+4)\).
Summing the recurrence over levels gives
\[
 r_{e,j}\le 1+164jb_*+2\sum_{i=0}^{j-1}r_{e-1,i}
 \le 165\cdot 3^{e-1}b_*(j+1)^e.
\]
Indeed the sum vanishes at \(e=1\), and for \(e\ge2\) it is at most
\(j\cdot165\cdot3^{e-2}b_*(j+1)^{e-1}\) by induction before the
factor two. This proves the length bound. Compute the length table
first. The evaluation tree has at most four children per node and
depth \(H\), hence \(O(m^2)\) nodes. Each uses polynomial time in
\(m+p\) for fixed \(d\), by Section~\ref{sec:seed}.
\end{proof}

\section{An exact expansion of a joint event}\label{sec:fourier}
A direct smoothing of a threshold on the cube can lose all the mass
at zero. We first replace its labels by strict integer inequalities.
The cost of Fourier inversion will depend on the logarithm of the
range of the integer polynomial.

\begin{lemma}\label{lem:fourier}
On \(m\) signs let \(N=\sum_{j=0}^{\min(m,d)}\binom mj\),
\(W=N\,N!\) and \(\Lambda=5(N+1)^2\).
Every indicator \(\ind_{\{S_{\pv}\in F\}}\) has a representation in
\(\ph_d\) of mass at most \((2\Lambda)^k\).
Consequently the phase generator at precision
\begin{equation}\label{eq:p}
 p=a+1+k(6+2d\,h(m))
\end{equation}
preserves each such event to error at most \(2^{-a-1}\).
\end{lemma}

\begin{proof}
Reduce powers using \(x_i^2=1\). For one gate let
\(f(x)=2\ind_{\{P(x)\ge0\}}-1\).
Add to \(P\) a positive constant smaller than every nonzero
\(|P(x)|\), taking any positive constant if \(P\) vanishes everywhere.
Rescale so that \(f(x)P_{\rm new}(x)\ge1\) for all \(x\).
Thus \(a_x\cdot c\ge1\) is feasible, where \(a_x\) is \(f(x)\)
times the row of all \(N\) squarefree monomial values. The rows span
\(\R^N\) by orthogonality of the monomials.

If the rows at equality have smaller rank, take a nonzero vector
annihilated by them and orient it to decrease some slack row value.
Move along this vector to the first new equality. The time is the
minimum of finitely many positive ratios of slack to rate of decrease.
The new row is independent of the old tight rows, which remain tight.
After at most \(N\) steps choose \(N\) independent tight rows.
Multiply the solution by the absolute determinant of this square
matrix. Cramer's rule and the permutation expansion, with entries
of modulus one also in the replaced column, give an integer
polynomial \(Q\) with coefficients of magnitude at most \(N!\).
It has the prescribed strict signs and \(1\le|Q(x)|\le W\).

Modulo \(q=2W+1\), the two labels are represented by the intervals
\(\{0,\ldots,W\}\) and \(\{W+1,\ldots,2W\}\).
For either interval \(I\), roots-of-unity orthogonality gives
\[
 \ind_I(Q(x)\bmod q)=
 \sum_{j=0}^{q-1}\widehat{\ind_I}(j)e^{2\pi i jQ(x)/q},
 \qquad
 \widehat{\ind_I}(j)=q^{-1}\sum_{t\in I}e^{-2\pi i jt/q}.
\]
The zero coefficient has modulus at most one. For \(1\le j<q\),
the geometric sum and the sine chord on \([0,\pi/2]\) give
\[
 |\widehat{\ind_I}(j)|\le\frac1{q|\sin(\pi j/q)|}
 \le\frac1{\min(j,q-j)} .
\]
Thus the mass is at most \(1+2\sum_{j=1}^W j^{-1}\le3+2\ln W
\le\Lambda\), since \(\ln W\le(N+1)\ln N\).
For each pattern multiply its \(k\) interval expansions. Every
product of phases remains one phase of degree at most \(d\).
Summing over at most \(2^k\) accepted patterns proves the mass bound.

Encode a subset by its increasing list padded with zeros to see
\(N\le(m+1)^d\). Hence \(2\Lambda\le40(m+1)^{2d}\le2^{6+2d\,h(m)}\).
Multiplication by \(2^{-p}\) proves the claim. Neither the integer
coefficients nor the frequencies enter the evaluator.
\end{proof}

\section{A common reduction in dimension}\label{sec:reduce}
We now prepare the reduction that allows us to apply
Lemma~\ref{lem:fourier} on a smaller cube. Always use the squarefree
representative of a polynomial on signs \emph{before} evaluating it
at any real vector. For \(P(x)=\sum_{|S|\le d}c_S x_S\), where
\(x_S=\prod_{i\in S}x_i\), put \(\|P\|^2=\sum_S c_S^2\), including
the constant. Monomial orthogonality makes this the second moment under
independent signs, independent standard normals, or any independent
mixture of these two coordinate types.

\begin{lemma}[Fourth moment]\label{lem:fourth}
For each such input,
\begin{equation}\label{eq:fourth}
 (\E P^4)^{1/2}\le\sum_S3^{|S|}c_S^2\le3^d\|P\|^2 .
\end{equation}
\end{lemma}
\begin{proof}
For a standard normal \(g\), symmetry kills the odd moments and
integration by parts in the density \((2\pi)^{-1/2}e^{-x^2/2}\)
gives \(\E g^{2s}=(2s-1)\E g^{2s-2}\).
Write \(P=U+x_iV\) with \(U,V\) independent of \(x_i\).
The conditional fourth moment is at most \(U^4+6U^2V^2+3V^4\).
Taking expectation and applying Cauchy--Schwarz to the middle term
bounds its square root by
\((\E U^4)^{1/2}+3(\E V^4)^{1/2}\).
Induction from the constant case proves \eqref{eq:fourth}.
\end{proof}

Choose the following parameters throughout the reduction,
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 A_0=64(d+1)^2,\qquad \beta=2^{-4d-6},\qquad L=4A_0/\beta,\\
 u=a+h(k)+5,\qquad B=2^u,\qquad
 \delta=B^{-L},\qquad \tau=B^{-16L},\qquad M=B^{64L}.
 \end{gathered}
\end{equation}
Here \(L\) is an integer. Choose pairwise uniform labels \(H_i\)
in \(\{0,\ldots,M-1\}\) and independently a \(4d\)-wise uniform
sign vector \(\sigma\). Define the random linear map \(J\) by
\((Jy)_i=\sigma_i y_{H_i}\).

\begin{proposition}[Signed dimension reduction]\label{prop:hash}
If \(n>M\) and \(Y\) is uniform on \(\cube M\), independently of \(J\),
then for every tuple in Theorem~\ref{th:joint},
\[
 \tv\big(S_{\pv}(JY),S_{\pv}(U_n)\big)\le 2^{-a-1}.
\]
The first law averages over both \(J\) and \(Y\).
\end{proposition}

The proof takes three steps. First we restrict influential coordinates
until every remaining polynomial has small influences relative to its
own second moment. Next we compare the two regular inputs through a
common Gaussian vector. Finally we show that fixing the queried signs
can be implemented at small cost. The following small-window estimate
will be used only at the Gaussian input.

\begin{lemma}[Gaussian small windows]\label{lem:window}
For \(\|P\|=1\) and a standard Gaussian vector \(g\) with independent
coordinates,
\begin{equation}\label{eq:window}
 \Pr(|P(g)|\le\delta)\le B^{-2}.
\end{equation}
\end{lemma}

\begin{proof}
Write \(\phi(t)=\Pr(|P(g)|\le t)\).
Take an independent copy \(g'\). For each angle \(v\), the vector
\(g\cos v+g'\sin v\) has the same law as \(g\) by rotational
invariance of the joint Gaussian density. For fixed \(g,g'\),
\(q(v)=P(g\cos v+g'\sin v)\) is a trigonometric polynomial with
frequencies in \([-d,d]\).

Suppose \(\sup|q|>s>t>0\). Let \(\alpha\) be the normalized circle
measure of \(\{|q|\le t\}\). If \(\alpha>0\), choose \(r=2d+1\)
points there at mutual circular distances at least \(\alpha/(2r)\)
in turns. Each choice excludes measure at most \(\alpha/r\), so this
is possible. Their chord distances are at least \(2\alpha/r\).
Multiplying by \(e^{idv}\) makes \(q\) a polynomial of degree at most
\(2d\) in \(e^{iv}\). Lagrange interpolation at the chosen points,
bounding numerator distances by two, gives
\(\sup|q|\le rt(r/\alpha)^{2d}\). Thus
\(\alpha\le r^2(t/s)^{1/(2d)}\).
In the other case \(\sup|q|\le s\), the values at \(0\) and
\(\pi/2\) both have modulus at most \(s\). These two values come from
independent Gaussian vectors. Averaging over \(g,g'\) proves
\[
 \phi(t)\le\phi(s)^2+(2d+1)^2(t/s)^{1/(2d)} .
\]

By \eqref{eq:fourth},
\(1=\E P(g)^2\le1/4+3^d\Pr(|P(g)|>1/2)^{1/2}\).
In particular \(\phi(1/2)\le1-1/(4\cdot9^d)\).
For \(t_j=2^{-A_0 2^j}\) we claim
\(\phi(t_j)\le(1-\beta)2^{-\beta 2^j}\) for \(j\ge0\).
The base follows from \((1-\beta)2^{-\beta}\ge1-2\beta\)
and \(2\beta\le1/(4\cdot9^d)\). For \(j\ge1\) take \(s=t_{j-1}\).
The additive term is at most
\[
 (2d+1)^2 2^{-A_0 2^j/(4d)}
 \le (\beta/2)2^{-\beta 2^j},
\]
since \(2d+1\le2^{2d}\) and \(2^j(A_0/(4d)-\beta)\ge8d+7\).
This fits the slack \(\beta(1-\beta)2^{-\beta 2^j}\)
after squaring. For the least \(j\) with \(2^j\ge2u/\beta\),
we have \(2^j<4u/\beta\), hence \(\delta\le t_j\) and
\(\phi(\delta)\le 2^{-2u}\).
\end{proof}

\subsection{One decision tree for the whole tuple}\label{sec:tree}
For each current restricted polynomial define
\[
 W=\|P\|^2,\qquad I_i=\sum_{S\ni i}c_S^2,\qquad
 V=\sum_i I_i\le dW.
\]
Call it regular if every \(I_i\le\tau W\).
Regularity can be lost when a different gate requests a query.
For instance, at cutoff \(1/3\) the polynomial
\(1+x_1+x_2+x_3\) is regular. After \(x_1=-1\), the two remaining
coordinates each have relative influence \(1/2\).

At each node, halt if every gate is regular. Otherwise choose an
offending pair of gate and coordinate by a fixed rule, charge that
gate one query, reveal the coordinate and recheck the entire list.
The untruncated procedure takes at most \(n\) queries. Truncate at
depth \(D_0\), where
\begin{equation}\label{eq:depth}
 r_0=2dB^{16L},\qquad b_0=4\cdot9^d u,\qquad
 D_0=kr_0 b_0\le B^{18L}.
\end{equation}
The inequality uses \(8d9^d\le2^L\le B^L\) and \(ku\le B^2\le B^L\).

\begin{lemma}\label{lem:tree}
Under uniform answers, the probability of reaching the truncation
depth with some gate still irregular is at most \(k/B\).
\end{lemma}
\begin{proof}
A query at \(i\) replaces the coefficient at \(S\), for \(i\notin S\),
by \(c_S\pm c_{S\cup\{i\}}\), using zero for missing coefficients.
Averaging over the sign preserves \(W\) and decreases \(V\) in
expectation by \(I_i\). Both assertions hold for every gate regardless
of which gate incurred the charge.

Start at any node and fix one gate. A zero polynomial receives no
further charges. Otherwise normalize it at this node to \(W_0=1\).
Stop the untruncated process at termination or at the \(r_0\)-th
additional charge to this gate, whichever occurs first. Let \(T\)
be the number of queries until then, \(J_0\) the number charged to
this gate, and \(A_s\) the flag for charging it after \(s\) answers,
set to zero once stopped. The expected drops in \(V\) give
\begin{equation}\label{eq:stop}
 d\ge\tau\E\sum_{s<T} A_s W_s
   =\tau\E[J_0W_T]\ge 2d\,\E[W_T\ind_{\{J_0=r_0\}}].
\end{equation}
For the equality, the next charge is known before the answer.
At a continuing node \(W_s\) is the conditional mean of \(W_T\) by
averaging over its stopping descendants. Multiplying by the flag
and summing gives the assertion, with all sums finite.

At a stopping leaf \(W_T\) is the conditional second moment of
the initial normalized polynomial. Hence \(\E W_T=1\), and
conditional Jensen with \eqref{eq:fourth} gives \(\E W_T^2\le9^d\).
By \eqref{eq:stop} at least half the \(W_T\)-mass lies on
\(J_0<r_0\). Cauchy--Schwarz yields
\(\Pr(J_0<r_0)\ge1/(4\cdot9^d)\).

Restart the argument at the actual nodes reached after each group
of \(r_0\) charges. The probability this gate receives \(r_0b_0\)
charges is at most \((1-1/(4\cdot9^d))^{b_0}\le e^{-u}\le B^{-1}\).
An unfinished path of length \(D_0\) makes some gate incur at least
that many charges. A union bound finishes the proof.
\end{proof}

At a finished leaf, evaluate constant gates exactly and take the
resulting section of the event. Divide each remaining polynomial
by its positive norm. Each now has \(\|P\|=1\) and \(I_i\le\tau\).

\section{Comparing regular inputs}\label{sec:regular}
Fix the normalized tuple at a finished leaf. Denote it again by
\(\pv\), of length \(k'\le k\), and assume \(k'>0\).
In this section \(J\) consists of the remaining rows of a fresh signed
map with the \emph{unconditional} law of Section~\ref{sec:reduce}.
Let \(X,Y\) be independent uniform signs on the remaining coordinates
and the buckets respectively. Let \(g,z\) be standard Gaussian
vectors on the corresponding spaces. All these vectors and the map
are mutually independent.

\subsection{Smooth upper and lower bounds}
Identify each bit with a sign, taking the label for a nonnegative
value to \(+1\). Let \(s\) be zero below \(0\), one above \(1\), and
on \([0,1]\) put
\[
 s(t)=140\int_0^t v^3(1-v)^3\,dv=35t^4-84t^5+70t^6-20t^7 .
\]
This nondecreasing function is \(C^3\) and its first three derivatives
are bounded by \(2^{16}\), as follows by differentiation. For
\(F\subseteq\cube{k'}\) define
\[
 \psi_F^-(v)=\sum_{\omega\in F}\prod_{j=1}^{k'}s(\omega_j v_j/\delta),
 \qquad \psi_F^+(v)=1-\psi^-_{F^c}(v).
\]
At most one pattern has a nonzero product. At a tie every product
vanishes. Thus the functions take values in \([0,1]\) and bracket
the event pointwise, including at ties. They coincide when every
\(|v_j|\ge\delta\). By \eqref{eq:window} their expected gap at
\(\pv(g)\) is at most \(k/B^2\), irrespective of dependence among
the gates.

Every partial derivative of either function of order one through
three is bounded in modulus by \(C_0\delta^{-3}\), with \(C_0=2^{52}\).
Indeed the differentiated coordinates have at most eight possible
sign choices and contribute at most \(2^{48}\delta^{-3}\) per
choice. The products on the untouched coordinates sum to at most
one by \(s(t)+s(-t)\le1\).

\begin{lemma}[Two comparisons with a common Gaussian input]\label{lem:smooth}
For either choice of the brackets \(\psi_1,\psi_2\), chosen separately,
\begin{equation}\label{eq:smooth}
 \begin{aligned}
 &\left|\E\psi_1(\pv(X))-\E\psi_1(\pv(g))\right|\\
 &\quad+\left|\E\psi_2(\pv(JY))-\E\psi_2(\pv(g))\right|
 \le 2^{A_0} k^3\delta^{-3}(\sqrt\tau+M^{-1/2}).
 \end{aligned}
\end{equation}
\end{lemma}

We prove the lemma in two steps. First we replace the bucket signs
by normals. Two coordinates may use the same bucket, so a monomial
that was squarefree may now contain a square. We remove such terms
temporarily. We then restore them and compare the correlated Gaussian
vector \(Jz\) with \(g\). In both steps we use
\(K=(4d)^{2d}\) as an upper bound on the expected absolute product of
up to \(4d\) marginally standard normal factors, allowing repetitions
and correlations. This follows from H\"older's inequality with exponent
\(4d\), padding by ones, and the normal moment formula.

\subsection{Replacing the bucket signs}
In comparing \(JY\) with \(Jz\), delete at both endpoints all
monomials in which two indices of the support have the same label.
For each polynomial, the deleted sum at either endpoint has second
moment at most \(Kd^2/M\). Conditional on the labels and bucket
values, distinct supports are orthogonal over the mask, since their
symmetric difference has size at most \(2d\). For a fixed support,
the probability of a collision is at most \(d^2/M\), and conditional
on the labels the expected square of the bucket product is at most
\(K\). Sum with weights \(c_S^2\). The first derivative bound and
Cauchy--Schwarz therefore charge the two deletions together at most
\(2C_0k\delta^{-3}d\sqrt{K/M}\) in the expectations.

Fix the labels. After deletion each bucket variable enters the
tuple affinely. In replacing the buckets in order, let \(V_b\)
be the slope of one polynomial in bucket \(b\), with other buckets
independent signs or normals. For that polynomial put
\[
 J_b^*=\sum_{i:H_i=b} I_i .
\]
Orthogonality over the mask gives \(\E V_b^2\le J_b^*\), since
all remaining bucket factors in one monomial are distinct.
The fourth moment agrees with that for independent masks, as each
term of its expansion uses at most \(4d\) mask coordinates.
With independent masks the slope is multilinear of degree at most
\(2d-1\) in the masks and the other bucket variables. Consequently
\eqref{eq:fourth} gives
\(\E|V_b|^3\le(\E V_b^4)^{3/4}\le3^{3d}(J_b^*)^{3/2}\).

Conditional on the mask and other buckets, expand
\(t\mapsto\psi_2(v+t\mathbf V_b)\) through order two at zero, where
\(\mathbf V_b\) collects the slopes. The first two moments match,
so the polynomial terms cancel. The remainder has modulus at most
\(C_0\delta^{-3}\|\mathbf V_b\|_1^3|t|^3/6\) by integrating the
third derivative. The sum of the third absolute moments for a sign
and a normal is at most \(1+3^{3/4}<6\). Also
\(\|v\|_1^3\le k^2\sum_j|v_j|^3\).

For each polynomial, pairwise uniformity gives
\[
 \sum_b J_b^*\le d,\qquad
 \E_H\sum_b(J_b^*)^2
 \le\sum_i I_i^2+\frac{(\sum_i I_i)^2}{M}\le d\tau+d^2/M .
\]
Cauchy--Schwarz followed by Jensen bounds
\(\E_H\sum_b(J_b^*)^{3/2}\) by \(d\sqrt\tau+d^{3/2}/\sqrt M\).
Thus the replacements after deletion cost at most
\[
 C_0 k^3\delta^{-3}3^{3d}
 \big(d\sqrt\tau+d^{3/2}/\sqrt M\big).
\]
For \(X\) versus \(g\), apply the same argument with each coordinate
in its own bucket. Independent auxiliary signs preserve both endpoint
laws. There is no deletion and only the term \(d\sqrt\tau\) remains
inside the parentheses.

\subsection{The covariance change for the signed map}
Use the original polynomials, with all terms restored. For fixed
\(J\) put \(\Delta=JJ^\top-I\) and
\(x_t=\sqrt{1-t}\,g+\sqrt t\,Jz\). Write \(\psi=\psi_2\), with
subscripts denoting partial derivatives at \(\pv(x_t)\).
For \(0<t<1\) the derivative of \(\E_{g,z}\psi(\pv(x_t))\) is
one half the expectation of
\begin{equation}\label{eq:hessian}
 \sum_{j,l}\psi_{jl}\nabla P_j(x_t)^\top\Delta\nabla P_l(x_t)
 +\sum_j\psi_j\tr\big(\Delta\nabla^2P_j(x_t)\big).
\end{equation}
Indeed, with \(F=\psi\circ\pv\), differentiating gives the dot product
of \(\nabla F(x_t)\) with
\(Jz/(2\sqrt t)-g/(2\sqrt{1-t})\).
For each underlying standard normal \(w\), integration of the density
derivative gives \(\E[w f(w)]=\E f'(w)\). Applying it to the first
derivatives of \(F\) cancels the denominators and gives the two
contractions of its Hessian with \(JJ^\top/2\) and \(-I/2\).
The chain rule gives \eqref{eq:hessian}. Polynomial bounds times
Gaussian densities justify differentiation on compact interior
intervals and the vanishing boundary terms. This works even for
singular covariance at the endpoint.

The derivatives of \(\psi\) depend on the map. We bound them in
sup norm \emph{before} taking moments of the contractions. Conditional
on the map, realize \(g_i=\sigma_i g'_i\) with \(g'\) a fresh standard
Gaussian vector independent of \(J,z\). Then
\[
 x_{t,i}=\sigma_i w_i,\qquad
 w_i=\sqrt{1-t}\,g'_i+\sqrt t\,z_{H_i}.
\]
Given the labels, \(w\) is independent of the mask and has standard
normal marginals. For normalized \(P,Q\) with coefficients \(p_S,q_T\)
the mixed contraction \(C(P,Q)=\nabla P(x_t)^\top\Delta\nabla Q(x_t)\)
is
\begin{equation}\label{eq:mixed}
 \sum_{S,T}p_S q_T \sigma_{S\triangle T}
 \sum_{\substack{i\in S,\ l\in T\\ i\ne l}}
 \ind_{\{H_i=H_l\}}\,w_{S\setminus\{i\}}w_{T\setminus\{l\}} .
\end{equation}
Here vector subscripts that are sets denote products. Indeed the
diagonal of \(\Delta\) vanishes, and its off-diagonal signs restore
exactly the two factors removed by differentiation.

In the square of \eqref{eq:mixed}, only quadruples satisfying
\(S\triangle T\triangle S'\triangle T'=\varnothing\) survive the
mask average by \(4d\)-wise uniformity. Each quadruple has at most
\(d^4\) choices of derivative indices. Conditional absolute moments
of the normal factors are bounded by \(K\). The two collisions together
cost at most \(1/M\), by keeping only the first collision.
With \(P_+,Q_+\) obtained by taking absolute values of the coefficients
and \(\xi\) independent uniform signs, the remaining coefficient sum is
\[
 \sum_{S\triangle T\triangle S'\triangle T'=\varnothing}
 |p_S q_T p_{S'} q_{T'}|
 =\E P_+(\xi)^2 Q_+(\xi)^2\le 9^d
\]
by Cauchy--Schwarz and \eqref{eq:fourth}. Thus
\(\|C(P,Q)\|_2\le d^2\sqrt K\,3^d/\sqrt M\), with the norm now
over the map and Gaussian inputs together.

The trace contraction for \(P\) is
\[
 \tr(\Delta\nabla^2P(x_t))
 =\sum_S p_S\sigma_S
   \sum_{\substack{i,l\in S\\i\ne l}}
      \ind_{\{H_i=H_l\}}\,w_{S\setminus\{i,l\}} .
\]
Only equal supports survive in its square. The same collision and
moment estimates give \(L^2\) norm at most \(d^2\sqrt K/\sqrt M\).
Summing the bounds in \eqref{eq:hessian}, integrating over interior
intervals and using bounded convergence at both endpoints bounds
the Gaussian discrepancy by
\[
 C_0 k^2\delta^{-3}d^2\sqrt K(3^d+1)/\sqrt M .
\]

\begin{proof}[Conclusion of the proof of Lemma~\ref{lem:smooth}]
Adding the estimates, the coefficient of
\(k^3\delta^{-3}(\sqrt\tau+M^{-1/2})\) is at most
\[
 C_0\big[2d\sqrt K+3^{3d}(2d+d^{3/2})+d^2\sqrt K(3^d+1)\big]
 \le 2^{A_0}.
\]
Indeed \(d\le2^d\), \(\sqrt K\le2^{d(d+2)}\) and \(3^d\le2^{2d}\)
bound the left side by \(2^{60+d^2+10d}\le2^{A_0}\).
\end{proof}

\section{Restoring the hash law after adaptive queries}\label{sec:paths}
Pairwise uniformity alone need not survive conditioning on distinct
labels at the queried coordinates. For example, take an affine map
of a binary field and project to low bits, as in Section~\ref{sec:seed}.
At input labels \(0,1,2,3\) in binary order the projected values
satisfy \(H_0\oplus H_1=H_2\oplus H_3\). Thus \(H_0\ne H_1\)
forces \(H_2\ne H_3\). We will compare probabilities on a fixed
path using the full law of the map.

\begin{proof}[Proof of Proposition~\ref{prop:hash}]
Choose a path of the truncated tree with independent uniform
answers independently of \(J,Y\). For each realized path write \(A\)
for the queried positions and \(\alpha_i\) for their answers.
Its ordinary weight is \(2^{-|A|}\). Let \(\mathcal E\) be the event
that the labels of \(A\) are distinct. For each fixed path,
\(\Pr_J(\mathcal E^c)\le D_0^2/M\). On \(\mathcal E\) set
\[
 Y'_{H_i}=\sigma_i\alpha_i\quad(i\in A),\qquad
 Y'_b=Y_b\quad(b\notin\{H_i:i\in A\}).
\]

For a fixed map, each path with distinct queried labels has probability
exactly \(2^{-|A|}\) under \(JY\), and the input conditional on
that path has law \(JY'\). Indeed each answer fixes a separate bucket
bit, and matching the answers forces all subsequent choices of query.
Summing these equalities and subtracting from one proves that the
\emph{aggregate} weight of the other paths is also the same under both
input laws. Their individual weights can differ.

Fix an event. On the paths with a collision replace the contribution
to its probability by the ordinary path weights times the ordinary
conditional event probabilities. The cost is at most their aggregate
weight, hence at most \(D_0^2/M\) after averaging over maps.
On unfinished paths with distinct labels make the same substitution
at cost at most \(k/B\) by Lemma~\ref{lem:tree}.

\paragraph{Cost of overwriting.}
Now fix a finished path and write \(J_{\rm tail}\) for the unqueried
rows. For each normalized remaining polynomial \(P\),
\begin{equation}\label{eq:overwrite}
 \E\!\left[\ind_{\mathcal E}
 |P(J_{\rm tail}Y')-P(J_{\rm tail}Y)|^2\right]\le 4dD_0/M .
\end{equation}
To see this, fix labels with distinct queried labels. The summand
for support \(S\) in the difference is
\[
 c_S\sigma_S
 \left(\prod_{i\in S}Y'_{H_i}-\prod_{i\in S}Y_{H_i}\right).
\]
The parentheses use bucket values and at most \(d\) signs of queried
coordinates. Two distinct supports leave an unmatched tail sign,
and altogether the product uses at most \(4d\) mask coordinates.
Thus the cross terms vanish. Each diagonal term is at most \(4c_S^2\)
and vanishes unless a label of \(S\) meets a queried label.
Averaging over unrestricted labels, the probability of such a
collision is at most \(dD_0/M\). Summing proves \eqref{eq:overwrite}.

\paragraph{Comparison on a finished path.}
Let \(q\) be the ordinary conditional event probability and \(F\)
the event on the remaining labels. Write \(Z'\) for its indicator
on the overwritten tail and \(Z^\pm=\psi_F^\pm(\pv(J_{\rm tail}Y))\)
for the two brackets on the unmodified tail. Under the substitutions
above, the path contributes its ordinary weight times
\(\E[\ind_{\mathcal E} Z'+\ind_{\mathcal E^c}q]\).
By the first derivative bound and \eqref{eq:overwrite},
\[
 \E[\ind_{\mathcal E}Z'+\ind_{\mathcal E^c}q]
 \le \E Z^+ +2C_0 k\delta^{-3}\sqrt{dD_0/M}+D_0^2/M .
\]
Indeed we first use the upper bracket on the overwritten tail, then
undo the overwrite, then bound
\(\E[\ind_{\mathcal E^c}(q-Z^+)]\) by \(\Pr(\mathcal E^c)\).
The lower bound uses \(Z^-\) and subtracts the same costs.
In particular \(\E Z^\pm\) now uses the unrestricted law of the map.

For the upper bound compare \(\E Z^+\) to \(q\) using the lower
bracket at the ordinary input. Lemma~\ref{lem:smooth} compares both
brackets to their expectations at the same Gaussian input, where
their gap is at most \(k/B^2\). Interchange the brackets for the
lower bound. When every gate is constant, the comparison at this
leaf is exact.

Averaging over the ordinary path weights yields the total error bound
\begin{equation}\label{eq:cost}
 \frac{k}{B}+\frac{2D_0^2}{M}+\frac{k}{B^2}
 +2C_0 k\delta^{-3}\sqrt{dD_0/M}
 +2^{A_0} k^3\delta^{-3}(\sqrt\tau+M^{-1/2}).
\end{equation}
In \eqref{eq:parameters} and \eqref{eq:depth} we have
\(2C_0\sqrt d,2^{A_0}\le B^L\), \(k\le B\) and \(D_0\le B^{18L}\).
Consequently the collision, overwrite and smooth comparison costs
together are at most
\[
 2B^{-28L}+B^{1-19L}+2B^{3-4L}\le B^{-2},
\]
using \(L\ge4\) and \(B\ge2\). Thus \eqref{eq:cost} is at most
\(3k/B\le2^{-a-1}\), as claimed.
\end{proof}

\section{The evaluator and seed length}\label{sec:map}
\begin{proof}[Proof of Theorem~\ref{th:joint}]
Use \eqref{eq:parameters} and put \(m=\min(n,M)\).
Compute \(p\) from \eqref{eq:p} at this \(m\), set
\(H=\lceil\log_2 m\rceil\), and compute the lengths in \eqref{eq:rec}.
The exact number of seed bits is
\begin{equation}\label{eq:exact}
 r=\min\{n,r_*\},\qquad
 r_*=\ind_{\{n>M\}}(2+4d)w(h(n))+r_{d,H}.
\end{equation}
If \(r_*\ge n\), return the \(n\) bits as signs. Otherwise use the
following two steps.
\begin{enumerate}
\item If \(n>M\), use the first \((2+4d)w(h(n))\) seed bits for
two independent field polynomials of Section~\ref{sec:seed}, with
two and \(4d\) coefficients respectively, in dimension \(w(h(n))\).
Evaluate at the \(n\) input labels starting at zero. Use the low
\(\log_2 M\) bits of the first evaluation at \(i\) for \(H_i\), and
the low bit of the second for \(\sigma_i\) in sign encoding. There
are enough field bits since \(M<n\). If \(n\le M\), take \(J\)
to be the identity with no prefix bits.
\item Use the remaining independent \(r_{d,H}\) bits for
\(D_{d,H}\) and take its first \(m\) signs as \(Y_*\).
Return \(JY_*\).
\end{enumerate}
Uniform buckets would cost at most \(2^{-a-1}\) by
Proposition~\ref{prop:hash}, or zero for the identity. For each
fixed map the polynomials \(P_j(Jy)\) on signs still have degree at
most \(d\), even when a bucket repeats. Reducing powers can only
decrease degree. Lemma~\ref{lem:fourier} and the block estimate
\eqref{eq:recerr} therefore give at most \(2^{-a-1}\) further error
for the same event. Averaging over maps and adding proves
\eqref{eq:joint}.

Finally \(H\le64Lu\), \(h(m)\le H+1\), \(p=O_d(ku)\) and
\(w(h(n))\le2h(n)\). The prefix in \eqref{eq:exact} costs
\(O_d(\log(n+1))\) bits, while the block generator costs
\(O_d(ku^{d+1})\). One can compare \(\lceil\log_2 n\rceil\)
with \(64Lu\) to choose \(m\) without building \(M\) when it exceeds
\(n\). All tables, field operations and seed splits use integer
arithmetic. The bounds in Sections~\ref{sec:seed} and~\ref{sec:phase}
give polynomial running time in \(n+k+a\) for fixed \(d\).
\end{proof}

\paragraph{What the upper bound leaves open.}
At \(a\ge2\), testing the first \(\min(n,k)\) coordinates forces
\(r\ge\min(n,k)\), since a shorter seed misses at least half the
uniform patterns. Also, a cylinder fixing \(t=\min(n,a-1)\) signs
is a single halfspace. Each of the \(2^t\) patterns has mass
\(2^{-t}>2^{-a}\), so every pattern must occur and \(r\ge t\).

For a dimension bound put \(q=\min(n,d)\) and
\(N_n=\sum_{j=0}^q\binom nj\). If \(a\ge q+2\), then
\(r\ge\lceil\log_2 N_n\rceil\). Indeed, fewer than \(N_n\) support
points would admit a nonzero multilinear polynomial of degree at
most \(q\) vanishing on the support, by homogeneous linear algebra.
Fixing the variables outside a highest-degree monomial leaves its
coefficient nonzero. Orthogonality thus ensures at least one nonzero
value on each such restricted cube, giving uniform nonzero mass at
least \(2^{-q}\). Orient the polynomial so that at least \(2^{-q-1}\)
of the cube has negative value. Its nonnegative threshold accepts the
whole support, a contradiction. These bounds do not determine the
optimal dependence on precision or on the number of gates.

\section{Why the two masks are independent}\label{sec:shared}
A natural way to shorten \eqref{eq:rec} would be to give both
children the same fresh mask. The next example isolates the limitation
of an argument based only on seed mixing and the two conditional
marginals. It uses a specially chosen shift law.

\begin{proposition}\label{prop:shared}
Fix \(d\ge2\), \(m\ge1\) and \(N=(d+1)m\). There are uniform
\(N\)-bit seeds \(V,W=V\oplus Z\), with \(Z\) independent of \(V\),
satisfying \eqref{eq:mix} with coefficient \((1-2^{1-d})^m\).
For a common independent uniform \(N\)-bit mask \(M_0\), the two
outputs
\(X=V\oplus M_0,\ Y=W\oplus M_0\)
are each uniform given the seeds and jointly \((2m-1)\)-wise uniform.
Yet a degree-\(d\) real phase has discrepancy one from independent
uniform inputs, and a degree-\(d\) threshold has discrepancy at least
\[
 \frac{3}{8(4(2+2^d)\sqrt m+1)} .
\]
\end{proposition}

\begin{proof}
Use bits indexed by \(1\le b\le m,\ 0\le j\le d\). Define
\[
 Q(z)=\sum_{b=1}^m\left(z_{b,0}+\prod_{j=1}^d z_{b,j}\right),
 \qquad F(z)=(-1)^{Q(z)} .
\]
The first control bit \(z_{1,0}\) balances the sign. Take \(Z\)
uniform conditional on \(F(Z)=1\), so its density relative to
uniform is \(1+F\). In one block the ordinary-bit factor is one
minus twice the all-ones indicator. Its constant Walsh coefficient
is \(c=1-2^{1-d}\), and every other coefficient has magnitude
\(2^{1-d}\le c\). Multiplication over disjoint blocks shows that
each supported frequency of \(F\) contains every control and has
coefficient of modulus at most \(c^m\). The all-controls frequency
attains this value. The parity argument for \eqref{eq:mix} gives
the claimed mixing.

Now \(X\) is uniform independent of \(Z\), and \(Y=X\oplus Z\).
The density of the pair is \(1+F(x\oplus y)\). Each nonconstant
Walsh term uses matching supports on the two sides of total size
at least \(2m\), proving the marginal assertion. On ordinary bits set
\[
 T(x,y)=\sum_{b=1}^m\left(x_{b,0}+y_{b,0}
               +\prod_{j=1}^d(x_{b,j}+y_{b,j})\right).
\]
Reduction modulo two gives \(e^{i\pi T}=F(x\oplus y)\).
Its expectation is one under the pair and zero under independent
uniform inputs. In fact the change in the probability of \(T=j\)
is \((-1)^j\Pr_{\rm unif}(T=j)\).

Under independent uniforms \(T\) is the sum of \(m\) independent
integers in \([0,L_0]\) with \(L_0=2+2^d\). Its variance is at most
\(mL_0^2\), so an interval of length \(4L_0\sqrt m\) contains at
least \(3/4\) of its mass by Chebyshev's inequality. Some level has
mass at least \(3/(4(4L_0\sqrt m+1))\). The change at that level
is the difference of the changes for two consecutive upper tails.
At least one tail therefore gives the required threshold. Affine
substitution gives the same conclusion on signs.
\end{proof}

For fixed \(d\) the discrepancy of this threshold decreases at most
on the scale \(m^{-1/2}\), while the mixing coefficient decreases
exponentially. The example rules out deducing the needed estimate
from the two marginal guarantees alone. It makes no claim about
the specific field shift in Section~\ref{sec:seed}.

\section{Finite checks}\label{sec:checks}
The accompanying Python program implements both evaluators and
checks finite examples with integers and rational numbers. The
universal bounds are proved above. Two examples illustrate where
the computations test an estimate and where they test an identity.

\paragraph{Changing the input measures.}
For an \(8\)-by-\(8\) phase matrix the singular values are
\(15,20,36,48\) divided by \(65\). At cutoff \(1/2\) the uniform
residual fourth moment is
\((15^4+20^4)/65^4=337/28561\).
Mixing each uniform measure with a point mass of weight
\(\rho=2^{-36}\) increases the moment by
\(2(15\cdot20/65^2)^2(2\rho^2-\rho^4)\) for every one of the
\(64\) point pairs. The program checks the four separate changes
of law in Lemma~\ref{lem:residual} and their bounds.

\paragraph{Joint labels and adaptive paths.}
For the scores \(x-y,y-x,2xyz+x-z\) on three signs, the program
checks all \(256\) events by exact Fourier inversion at period nine,
using \(\zeta^6+\zeta^3+1=0\) for a primitive ninth root.
It also tests the stopped charge identity on \(48\) tree examples,
the conditional path laws for \(64\) projected label vectors,
and mixed and trace moments by Gaussian pairings.
Further checks cover the field construction, seed lengths, integer
margins, smooth bounds and the shared-mask example.

A full-precision uncapped linear evaluation uses \(32{,}768\) signs.
A cubic comparison of recursive and breadth-first evaluation uses
reduced precision to exercise the seed splits. Large examples use
only the length recurrence. The constants in \eqref{eq:parameters}
preclude a full compressed cubic run at these scales.

\pdfbookmark[1]{Formalization}{formalization}\section*{Formalization}
The companion archive contains Lean~4 proofs of all eleven numbered
results. For each fixed degree \(d\), the polynomial \texttt{clockPoly d}
bounds the work of constructing and evaluating either generator
on every seed. Its argument is \(n+k+a\) in Theorem~\ref{th:joint}
and \(m+p\) in Theorem~\ref{th:phase}. The evaluator charges for word
operations, indexed reads, loops and array construction. Compiler
transformations and hardware instruction counts lie outside this model.

In Lemma~\ref{lem:smooth} the formal proof uses one random switch per
bucket to compare the signed input with independent signs. It then uses
a single product of standard normal coordinates for both comparisons.
This finite switch argument replaces the Gaussian covariance
interpolation in the proof above. The independent program
\texttt{verify.py} checks finite examples.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}